\documentclass[11pt,letterpaper]{amsart}
\usepackage[left=77bp,top=85.2bp,textwidth=463pt,textheight=660pt]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{fancyvrb,xcolor}
\definecolor{crossref}{rgb}{0,0,.7}
\definecolor{weblink}{rgb}{.36,0,.36}
\usepackage[colorlinks,linkcolor=crossref,citecolor=crossref,urlcolor=weblink,
  pdftitle={A Counterexample to Guy's Periodicity Conjecture for Octal Games},
  pdfsubject={Octal games and eventually periodic Grundy sequences}]{hyperref}
\input{glyphtounicode}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheoremstyle{result}{6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}%
  {\itshape}{}{\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{crossref}{#3})}}}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Lset}{\mathcal L}
\newcommand{\Rset}{\mathcal R}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}
\newcommand{\T}{\mathcal T}
\newcommand{\hits}{\mathcal H}
\newcommand{\aux}{S_{\mathrm{aux}}}
\newcommand{\gate}{S_{\mathrm{gate}}}
\newcommand{\partproof}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\DeclareMathOperator{\mex}{mex}

\title[Guy's periodicity conjecture for octal games]{A Counterexample to Guy's\\ Periodicity Conjecture for Octal Games}

\author[Charlie Eggimann]{Charlie Eggimann\textsuperscript{*}}
\thanks{* Email: \texttt{ceggimann@ufl.edu}}

\author[Leon Grigoruk]{Leon Grigoruk\textsuperscript{\dag}}
\thanks{\dag\ Email: \texttt{leongrigoruk@ufl.edu}}
\dedicatory{\normalfont December 14, 2026}

\begin{document}
\begin{abstract}
We construct a counterexample to Richard Guy's conjecture that the nim-sequence for every finite octal game is eventually periodic. The nim-sequence of the counterexample is bounded by $810$. Along an arithmetic progression of heap sizes indexed by $i=1,2,\ldots$, the nim-value is $810$ exactly when $i$ is a power of $4$. We start by describing these powers by an equation involving sums and intersections of sets of integers. We then construct an octal game that encodes the solution of the equation, using a move between two heaps to test the intersection. We also characterize eventual periodicity in terms of the smaller part of a split. 

\end{abstract}
\maketitle

\section{Authors' Note}
The authors made no mathematical contributions to this paper and did not attempt to verify the results prior to submission. The proof and all text from the introduction onward were generated by AI. We are posting these results to share them with the mathematics community. Anyone can produce research on Guy's Periodicity Conjecture using these results; we do not take credit for them. We plan on digesting, writing up, and extending the results in the coming weeks. Feel free to contact us at the email addresses listed below.

\section{Provenance Statement}
The proof and text were generated by a swarm of Astra 6.3 and Sol 6.2 agents using Codex. A more detailed explanation of our methodology will be provided in a subsequent paper.

\section{Introduction}

\subsection{Main result}
An \emph{octal game} is played with finitely many heaps of counters.
Two players move alternately. A move consists of taking \(k\) counters
from a single heap and leaving the remaining counters in zero, one or two
nonempty heaps. Leaving zero heaps means taking the whole heap. When
two heaps are allowed, every partition into two positive parts is legal,
including a partition into equal parts. A player unable to move loses.

For each \(k\), the octal digit \(d_k\) is the sum of those of \(1,2,4\)
for which it is legal to leave zero, one, two heaps, respectively. Thus
\(d_k=5\), for example, allows taking a heap of size \(k\) or splitting
one of size at least \(k+2\) after removing \(k\) counters. At \(k=0\) only a split can
be allowed. The game is \emph{finite} if only finitely many digits are
nonzero. Our game has \(d_0=0\).

Write \(\N=\{0,1,2,\ldots\}\). The \emph{mex} of a finite subset of
\(\N\) is the least element of \(\N\) outside that set. Write \(\oplus\)
for bitwise exclusive or. Let \(T_0,U,S\) be the sets of removals
allowing zero, one, two heaps, respectively. By the Sprague--Grundy
theorem~\cite{sprague,grundy}, the value of two heaps is the exclusive or
of their individual values. Thus the Grundy value \(g(n)\) of one heap
of size \(n\) is given by \(g(0)=0\) and, for \(n>0\),
\begin{equation}\label{eq:mex}
\begin{split}
g(n)=\mex\bigl(&\{0:n\in T_0\}\ \cup\
                 \{g(n-k):k\in U,\ k<n\}\\
               &{}\cup\{g(i)\oplus g(j):i,j\ge1,\ n-i-j\in S\}\bigr).
\end{split}
\end{equation}
The values inside the mex are the \emph{option values} at \(n\).
The sequence \(g\) is \emph{eventually periodic} if there are positive
integers \(p,N\) such that \(g(n+p)=g(n)\) for every \(n\ge N\).

\begin{theorem}[Main theorem]\label{th:main}
There is a finite octal game whose Grundy sequence is bounded by \(810\)
and is not eventually periodic. More precisely, put \(M(j)=512(61+5j)+12\).
For every positive integer \(a\), the game satisfies
\[
  g\bigl(M(1296a-960)\bigr)=810
    \quad\Longleftrightarrow\quad
  a=4^m\ \text{for some }m\in\N .
\]
\end{theorem}

The game has \(217\) distinct removals allowing a split. Its last
nonzero digit is at \(k=5\,378\,427\). We specify the moves by formulas,
so that the string of digits need not be written out.

\subsection{Background and prior work}
Guy and Smith~\cite{gs} studied the Grundy sequences of octal games and
gave a criterion for proving periodicity by checking a finite interval.
Guy~\cite[Problem~2]{guy} asked whether every finite octal game is
eventually periodic. See also Nowakowski~\cite[Problem~A2(2)]{now}
and the formulation as Guy's conjecture in Duch\^ene, Marsault, Parreau
and Rigo~\cite[Conjecture~2]{dmpr}. Theorem~\ref{th:main} answers
this question in the negative.

Suppose no split is allowed and every removal is at most \(K\ge1\).
For \(n>K\), the preceding \(K\) values determine \(g(n)\le |U|\).
Some block of length \(K\) must recur, forcing periodicity from then on.
With infinitely many removals, even subtraction games can have bounded
aperiodic sequences~\cite{fox,lf}.

A split permits both surviving heaps to be large. In some games one
can still determine the next value from a bounded number of previous
values, using the sparse space method of Berlekamp, Conway and
Guy~\cite[Ch.~4]{ww}. See also Gangolli and Plambeck~\cite{gp},
Flammenkamp~\cite{flamm} and Siegel~\cite[Part~IV, Sec.~2]{siegel}.
In Appendix~\ref{app:bound} we give a necessary and sufficient condition
for eventual periodicity. It asks whether every value below the mex can
be obtained, whenever a split is needed, with a uniformly bounded smaller
part. In our example a single option value sometimes requires two parts
of size \(n/2-O(1)\).

There is also a connection with formal languages. Waldmann~\cite{waldmann}
characterized eventual periodicity by the finiteness of the collection of
nonempty Grundy languages and the regularity of each of them. See
\cite[Theorem~3]{dmpr}. Our starting point is a construction of
Je\.z~\cite{jez,jezjournal} in the theory of conjunctive grammars
introduced by Okhotin~\cite{okhotin}. Je\.z and Okhotin~\cite[Example~1]{jezok}
describe four sets of integers by equations using addition and intersection.
Okhotin and Rondogiannis~\cite{or} encoded these sets in one unknown
using a union of four intersections. Here we use several copies of two
of the sets to obtain just one intersection.

\subsection{Proof outline}
For a fixed removal \(k\), a split into heaps of sizes \(i,j\) is
possible precisely at size \(i+j+k\). This explains why addition occurs
in the proof. Lemma~\ref{lem:arith} gives a way to recognize powers of
four by two tests for membership in sums of sets. The difficulty is to
require \emph{both} tests to succeed when a player can choose either
of two moves.

Lemma~\ref{lem:game} assigns two heaps to each index. The first has
value \(704\) exactly when the first test succeeds. When the second test
succeeds, the second heap has all option values below \(810\), with one
possible exception, namely \(704\). A move to the first heap fills
the gap if and only if the first test succeeds. We prove the
description by induction on heap size. The program in
Appendix~\ref{app:code} checks the initial interval and finitely many
identities of residues used in the induction.
\section{An equation for the powers of four}\label{sec:arith}

For sets of integers \(A,B\), put \(A+B=\{a+b:a\in A,\ b\in B\}\).
Let \(E\) be a finite subset of \(\N\), and let \(I,J\) be finite sets
of positive integers. Consider the equation
\begin{equation}\label{eq:set}
 Z=\Lset\cap\Rset,\qquad
 \Lset=E\cup(Z+Z+I),\qquad \Rset=E\cup(Z+Z+J).
\end{equation}
It has a unique solution \(Z\subseteq\N\). Indeed, to decide whether
\(j\) belongs to \(Z\), one only needs to know which nonnegative integers
less than \(j\) belong to \(Z\), since all shifts in \(I,J\) are positive.

Put \(Y_t=\{t4^m:m\in\N\}\). We will place copies of
\(Y_1,Y_2,Y_3,Y_6\) in distinct residue classes. To describe the copies,
take a finite set of labels. Give each label \(i\) a weight \(t_i\)
in \(\{1,2,3,6\}\) and an integer offset \(z_i\). For a pair \(A=ab\)
of labels put \(z_A=z_a+z_b\). Pairs are unordered and repetitions
are allowed. Choose two pairs \(L_i,R_i\) for each \(i\), with weights
as follows.
\[
\begin{array}{c|cc}
 t_i&\text{weights in }L_i&\text{weights in }R_i\\ \hline
 1&(2,2)&(1,3)\\
 2&(1,1)&(2,6)\\
 3&(1,2)&(6,6)\\
 6&(1,2)&(3,3)
\end{array}
\]

\begin{lemma}\label{lem:arith}
Let \(d\) be a positive integer. Suppose the \(z_i\) are distinct
modulo \(d\), and \(dt_i+z_i\ge0\) for all \(i\). Define
\[
  \ell_i=z_i-z_{L_i},\qquad r_i=z_i-z_{R_i}.
\]
Suppose these shifts are positive and, for all labels \(i,h\) and
all pairs \(A,B\),
\begin{equation}\label{eq:separation}
 z_A+\ell_i\equiv z_B+r_h\pmod d
 \quad\Longrightarrow\quad i=h,\quad A=L_i,\quad B=R_i .
\end{equation}
Then for \(E=\{dt_i+z_i:t_i\ne6\}\), \(I=\{\ell_i\}\) and \(J=\{r_i\}\),
the solution of~\eqref{eq:set} is
\[
               Z=\bigcup_i\{dt_i4^m+z_i:m\in\N\}.
\]
\end{lemma}

\begin{proof}
We start with four identities from Je\.z's construction~\cite{jez,jezjournal,jezok}.
\begin{equation}\label{eq:four}
\begin{aligned}
 (Y_2+Y_2)\cap(Y_1+Y_3)&=Y_4,&
 (Y_1+Y_1)\cap(Y_2+Y_6)&=Y_8,\\
 (Y_1+Y_2)\cap(Y_6+Y_6)&=Y_{12},&
 (Y_1+Y_2)\cap(Y_3+Y_3)&=Y_6 .
\end{aligned}
\end{equation}
In the first identity two unequal exponents on the left give a number
with two ones in binary. On the right they give three ones, since the
one in \(4^a\) is disjoint from the two in \(3\cdot4^b\) for \(a\ne b\).
Equal exponents on either side give precisely \(Y_4\). For the second
identity the counts of ones for unequal exponents are again two and
three. Equal exponents now give \(Y_2\) on the left and
\(Y_8\subseteq Y_2\) on the right.

In each of the last two identities, \(Y_1+Y_2\) consists of the
numbers with exactly two ones, one in an even position and one in an
odd position. On the right, unequal exponents give four ones. Equal
exponents give two adjacent ones, hence a number on the left. Doubling
\(Y_6\) and \(Y_3\) in this way gives \(Y_{12}\) and \(Y_6\), respectively.

Now substitute the proposed union in \eqref{eq:set}. Apart from the
common set \(E\), we have to intersect two sets of sums. A sum from
labels \(A\) with shift \(\ell_i\) can equal a sum from labels \(B\)
with shift \(r_h\) only if the congruence in~\eqref{eq:separation}
holds. The two representations therefore come from the same row.
By the choice of shifts, their offsets agree as integers,
\[
               z_{L_i}+\ell_i=z_i=z_{R_i}+r_i .
\]
Subtracting \(z_i\) and dividing by \(d\) leaves exactly the corresponding
intersection in~\eqref{eq:four}. Conversely, every element of that
intersection gives both required representations after multiplication
by \(d\) and addition of \(z_i\).

For \(t_i=1,2,3\) this gives every term of the copy except its first
term, which is supplied by \(E\). For \(t_i=6\) it gives the entire
copy. The proposed union therefore solves~\eqref{eq:set}, as desired.
\end{proof}

\section{Representing the equation by an octal game}\label{sec:game}

Let \(Q=512\), \(B=30Q\), and write \(\rho(n)\) for the least
nonnegative residue of \(n\) modulo \(Q\). We call \(\rho(n)\) the
\emph{ordinary value} at \(n\). A value less than \(Q\) is called
\emph{low}. We write a \emph{high} value in the form \(Q+h\), where
\(0\le h<Q\), and call \(h\) its \emph{tag}. The reason for choosing
a power of two is that for \(0\le h,t,b<Q\) we have
\begin{equation}\label{eq:xor}
  (Q+h)\oplus(Q+t)=h\oplus t,\qquad
  (Q+h)\oplus b=Q+(h\oplus b).
\end{equation}
In particular two high values give a low option value, whereas a high
value and a low value give a high option value.

\begin{lemma}\label{lem:game}
Let \(E,I,J\) be as in~\eqref{eq:set} and let \(Z\) be its solution.
For every sufficiently large multiple \(P\) of \(Q\) there is a finite
octal game with \(0\le g(n)\le810\) for all \(n\), such that
\[
  g(61Q+12+Pj)=810\quad\Longleftrightarrow\quad j\in Z
  \qquad(j\in\N).
\]
It suffices that \(P\ge5Q\) and that all removals in~\eqref{eq:gate}
below exceed \(B\).
\end{lemma}

\begin{proof}
We first describe the intended values. A type \(v\) is a pair \((a_v,h_v)\) consisting of a base size and a
tag. The following five types form the set \(\V\). Each gives a
progression \(v(j)=a_v+Pj\), \(j\in\N\). Two types \(N,X\) have the
same base size, so there are only four progressions. Write
\(M_P(j)=N(j)=X(j)\).
\begin{equation}\label{eq:values}
\begin{array}{c|ccccc}
 v&F&N&X&C&D\\ \hline
 a_v&60Q+46&61Q+12&61Q+12&120Q+359&180Q+298\\
 h_v&192&192&298&260&264\\
 \{j:g(v(j))=Q+h_v\}&\Lset&\Rset\setminus\Lset&Z&Z&Z
\end{array}
\end{equation}
The last row is what we will prove. All sizes greater than \(B\)
other than those specified by this row are to have their ordinary
values. The heaps \(F(j),M_P(j)\) test membership in \(\Lset,\Rset\),
respectively. The heaps \(C(j),D(j)\) record membership in the
intersection using two different tags.

\partproof{The fixed heaps}
For \(0\le n\le B\) start with \(f(n)=\rho(n)\), and interchange the
values at \(Q,Q+1\), giving \(1,0\), respectively. Also set
\(f(a_v)=Q+h_v\) for the following fixed types, called \emph{anchors}.
They form the set \(\A\), and each has index zero only.
\[
\begin{array}{c|rrrrrr}
 a_v&2Q+1&3Q&3Q+1&4Q&4Q+1&5Q\\
 h_v&0&0&1&1&2&6
\end{array}
\qquad
\begin{array}{c|rrrrr}
 a_v&9Q&13Q&17Q&21Q&25Q\\
 h_v&12&18&27&46&77
\end{array}
\]
Denote the first anchor by \(A_0\) and the last five by \(H_h\)
according to their tags \(h\). Put \(\T=\A\cup\V\).
We will show that \(g(n)=f(n)\) for \(0\le n\le B\).

\partproof{The rules of the game}
The moves leaving zero or one heap are given by
\[
 \begin{split}
 T_0&=\{1,\ldots,Q\}\cup\{9Q,13Q,17Q,21Q,25Q\},\\
 U&=\{k:0<k<4Q,\ Q\nmid k\}\setminus\{Q-1\}.
 \end{split}
\]
Call a move leaving one heap a \emph{unary move}. There will be two
sets of split removals. For the first set, denoted by \(\gate\), take
each triple \(v,w,u\) in the table and every \(s\) in the indicated set.
Include the removal
\begin{equation}\label{eq:gate}
                    k=a_u+Ps-a_v-a_w .
\end{equation}
\[
\begin{array}{cc|cc@{\qquad\qquad}cc|cc}
 v&w&u&s\text{ in}&v&w&u&s\text{ in}\\ \hline
 H_{46}&A_0&F&E & H_{12}&A_0&X&E\\
 X&C&F&I & C&D&X&J\\
 X&H_{77}&C&\{0\} & C&H_{46}&D&\{0\}
\end{array}
\]
The intended parts have types \(v,w\), and \(u\) specifies the
original size. Parts of indices \(i,j\) give the original index \(i+j+s\). Each row satisfies
\(h_v\oplus h_w=\rho(a_u)\). For example, the row \(X,C,F\) gives
\[
  M_P(i)+C(j)+k=F(i+j+s),\qquad
  (Q+298)\oplus(Q+260)=46 .
\]
We will also account for every other partition allowed by that digit.

For the seed rows and the two rows with shift zero, the base difference
\(a_u-a_v-a_w\) already exceeds \(B\). For the two remaining rows all
shifts are positive. Thus the size condition in the lemma holds for
all sufficiently large \(P\).

\partproof{The auxiliary removals}
Call an option at size \(n\) a \emph{hit} if its value is \(\rho(n)\).
Two high parts of types \(v,w\) give a hit after removal of \(k\)
exactly when the unordered pair \(vw\) belongs to
\begin{equation}\label{eq:hits}
 \hits(k)=\{vw:v,w\in\T,\ \rho(a_v+a_w+k)=h_v\oplus h_w\}.
\end{equation}
We also want to exclude certain high option values. If a heap of
type \(v\) splits after removal of \(k\) and one part has type \(w\),
the other has residue \(r=\rho(a_v-a_w-k)\). Under our proposed
description, if this other part has low value, that value belongs to
\[
  \Lambda(r)=
   \begin{cases}
     \{0,1\}&\text{if }r=0,1,\\
     \{r\}&\text{otherwise}.
   \end{cases}
\]
The first case allows for the interchange at \(Q,Q+1\).
By~\eqref{eq:xor}, to obtain option value \(Q+h_v\) using a high
part of type \(w\), it is necessary that
\begin{equation}\label{eq:conflict}
          h_v\oplus h_w\in\Lambda\bigl(\rho(a_v-a_w-k)\bigr).
\end{equation}
We call this a conflict at \((v,w)\). Both tests
\eqref{eq:hits} and~\eqref{eq:conflict} depend only on \(\rho(k)\).

For each \(s\in\{3,5,\ldots,Q-3\}\), keep \(s\) if
\(\hits(s)=\varnothing\) and there is no conflict at any
\((v,w)\in\V\times\T\). For each retained \(s\) include in \(\aux\)
the least \(k>Q\) congruent to \(s\) modulo \(Q\) such that
\[
 \text{if }v,w\in\A\text{ and there is a conflict at }(v,w),
               \quad k\ge a_v-a_w .
\]
This last inequality prevents a positive second part in the case of
a conflict between anchors. Such a \(k\) exists and is at most \(B\),
since \(25Q+s\) exceeds every difference of anchor sizes. This completes
the game, with \(S=\gate\cup\aux\).

\partproof{The finite checks}
We use three facts, verified in parts B, C and D of the program in
Appendix~\ref{app:code}.

\smallskip
\noindent (i) For each row \(v,w,u\) of~\eqref{eq:gate}, the removal
has residue in \(\{3,5,\ldots,Q-3\}\), the set \(\hits(k)\) consists
of the single pair \(vw\), and it has no conflict in \(\V\times\T\).
It suffices to check \(a_u-a_v-a_w\) for each row, since \(Q\mid P\).

\smallskip
\noindent (ii) The function \(f\) satisfies the mex recurrence
\eqref{eq:mex} for \(1\le n\le B\). The check uses all positive
partitions. For each total \(m\) it computes the values
\(f(i)\oplus f(m-i)\), \(1\le i\le m/2\), just once. No removal in \(\gate\) is possible in this interval.

\smallskip
\noindent (iii) Let \(R_*=\{\rho(a_w):w\in\T\}\) and put
\[
 W_v=\{h_w\oplus r:w\in\A,\ k\in\aux,\
                  r=\rho(a_v-a_w-k),\ r\notin R_*\}.
\]
Then
\begin{equation}\label{eq:tags}
 \{0,\ldots,h_v\}\setminus W_v=
 \begin{cases}
     \{192,298\}&\text{if }v=X,\\
     \{h_v\}&\text{if }v=F,C,D .
 \end{cases}
\end{equation}
To see why this suffices, use \(w\) as one part of a split at \(v(j)\). The other part has size \(a_v+Pj-a_w-k>0\),
since \(a_v>60Q\), \(a_w\le25Q\) and \(k\le30Q\). Its residue \(r\)
is independent of \(j\). When \(r\notin R_*\) it must have ordinary
value under the proposed description, since every exception has
residue in \(R_*\). Thus the same choice of \(w,k\) supplies tag
\(h_w\oplus r\) for every \(j\).
\smallskip

\partproof{Induction on the heap size}
By (ii) and \(f(0)=0\), the assertion holds through \(B\). Fix
\(n>B\) and suppose that the description holds for all smaller heaps.
Put \(r=\rho(n)\). For every low value \(b\ne r\) put
\(\delta=\rho(n-b)\). The two unary removals \(Q+\delta,2Q+\delta\)
belong to \(U\). Both resulting heaps exceed \(25Q\), have residue
\(b\), and differ in size by \(Q\). At most one can be high, since
each of the four progressions has a different residue and their common
step is \(P\ge5Q\). Thus \(b\) is available.

No unary move gives \(r\), since all targets exceed \(25Q\) and no
unary removal is divisible by \(Q\). Taking all is impossible. We have
proved that \(g(n)=r\) unless a split hits. In the latter case every
low value is available.

Two ordinary parts cannot give a hit. Their exclusive or has the parity
of their size sum \(n-k\), opposite to that of \(r\) since \(k\) is
odd. If both parts are among \(Q,Q+1\), both parities are reversed
and the same argument applies. With one such part and an ordinary
part of value \(b\), the option value is \(1\oplus b=b\pm1\) for the
part of size \(Q\), or \(b\) for the part of size \(Q+1\). A hit would
require \(k\equiv\pm1\pmod Q\), which is excluded. One high part and
one low part give a high value.

Consequently every hit uses two high parts. By~\eqref{eq:hits} and (i)
only the prescribed pairs in~\eqref{eq:gate} can give hits. Conversely,
whenever the two prescribed types occur at the indicated indices, the
corresponding split is legal and gives a hit. By induction the two
seed rows give \(E\) at both \(F\) and \(M_P\). The sum rows give
\(Z+Z+I\) at \(F\) and \(Z+Z+J\) at \(M_P\). The last two rows copy
the indices of type \(X\) to \(C\) and those of type \(C\) to \(D\).
Thus the sets of indices giving hits on \(F,M_P,C,D\) are precisely
\(\Lset,\Rset,Z,Z\), respectively. No other size above \(B\) has a hit.

\partproof{The intersection}
At a hit it remains to find the least missing high value. A high option
from a split requires exactly one high part, by~\eqref{eq:xor}. The
absence of conflicts therefore excludes the proposed tags from all split
options. At the main heap this excludes \emph{both} tags \(192,298\),
since \(a_N=a_X\). By~\eqref{eq:tags} all smaller tags are supplied,
with the sole exception of \(192\) below \(298\) at the main heap.

A unary move can supply an excluded tag only by going to a smaller
heap with that same tag. No anchor is in range. Within one progression
the step exceeds every unary removal. The only repeated tag among the
variable types is \(h_F=h_N=192\). Now
\[
  M_P(j)-F(j)=Q-34\in U,\qquad P-(Q-34)\ge4Q+34>\max U .
\]
Thus the only possible move supplying the missing tag is from \(M_P(j)\)
to \(F(j)\), and it does so exactly when \(j\in\Lset\). We obtain
\[
 g(M_P(j))=
 \begin{cases}
  12  &\text{if }j\notin\Rset,\\
  704 &\text{if }j\in\Rset\setminus\Lset,\\
  810 &\text{if }j\in\Rset\cap\Lset .
 \end{cases}
\]
At \(F,C,D\) the proposed tags are the least missing ones at a hit.
This proves~\eqref{eq:values} and completes the induction.
\end{proof}

In fact, eventual periodicity is preserved in both directions. If \(g\)
is eventually periodic then so is its restriction to \(M_P(j)\), hence
so is membership in \(Z\). Conversely, an eventually periodic subset of
\(\N\) is a finite union of singletons and arithmetic progressions with
a common difference. Sums of two such sets with the same difference
have the same form. Thus \eqref{eq:set} makes \(\Lset,\Rset\) eventually
periodic whenever \(Z\) is. A common eventual period \(p\) of the three
sets gives an eventual period \(Pp\) of \(g\) by~\eqref{eq:values}.

\section{Proof of the main theorem}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We apply Lemmas~\ref{lem:arith} and~\ref{lem:game} in succession.

\partproof{Step 1. Choosing the eight labels}
Take \(d=1296\). In the last two rows of the following table, \(ab\)
denotes the pair of labels \(a,b\).
\begin{equation}\label{eq:data}
\begin{array}{c|rrrrrrrr}
 i&0&1&2&3&4&5&6&7\\ \hline
 t_i&1&2&1&1&2&2&3&6\\
 -z_i&960&954&589&709&1309&1285&1837&1525\\
 L_i&11&00&11&11&00&00&01&01\\
 R_i&26&47&36&26&57&47&77&66
\end{array}
\end{equation}
For example, label 0 supplies the seed \(336\) and the shifts
\(\ell_0=948\), \(r_0=1466\). The two sums giving the next term
of this copy are
\[
        1638+1638+948=4224=707+2051+1466 .
\]
Part A of the program checks the weights of the input pairs, the
nonnegativity of the starting indices, the distinctness of the
offsets modulo \(1296\) and the positivity of the shifts. For
\eqref{eq:separation}, there are \(8\binom{9}{2}=288\) choices on
each side. Comparing each left residue with every right residue gives
exactly the eight equalities with \(i=h\), \(A=L_i\), \(B=R_i\).
Lemma~\ref{lem:arith} now gives
\[
             Z=\bigcup_{i=0}^7\{1296t_i4^m+z_i:m\in\N\}.
\]
Only label 0 has residue \(-960\) modulo \(1296\). Since its weight
is 1, for every positive integer \(a\) we have
\begin{equation}\label{eq:readout}
           1296a-960\in Z\quad\Longleftrightarrow\quad
           a=4^m\ \text{for some }m\in\N .
\end{equation}

\partproof{Step 2. Choosing the game}
Use the sets \(E,I,J\) just obtained and take \(P=5Q\) in
Lemma~\ref{lem:game}. Part B of the program checks that each removal
in~\eqref{eq:gate} exceeds \(B\). The remaining checks in the lemma
are independent of \(E,I,J\). The game has \(185\) auxiliary and \(32\)
prescribed split removals, and its largest removal is \(5\,378\,427\),
as verified in part D. Since \(M_P(j)=M(j)\) for this choice of \(P\),
we obtain the asserted values of \(g\) from~\eqref{eq:readout}.

\partproof{Step 3. Excluding a period}
Suppose \(g\) has period \(p>0\) beginning at \(N\). Choose \(a=4^m\)
large enough that \(M(1296a-960)\ge N\) and \(p<3a\). Increasing \(a\)
by \(p\) increases the heap size by \(1296Pp\), a multiple of \(p\).
Thus \(g(M(1296(a+p)-960))=810\). By~\eqref{eq:readout} and
Lemma~\ref{lem:game}, \(a+p\) is a power of four. This contradicts
\(4^m=a<a+p<4a=4^{m+1}\).
\end{proof}

\clearpage
\appendix
\section{Bounded witnesses for splits}\label{app:bound}

A \emph{witness} for a value is a move giving that value. For a fixed
\(b\in\N\), call a move \emph{short} if it leaves at most one heap or
splits with one part of size at most \(b\).

\begin{theorem}\label{th:split}
For a finite octal game the following conditions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] The Grundy sequence is eventually periodic.
\item[\textup{(ii)}] There is a bound \(b\) such that every split can be
replaced by a short split with the same removal and the same two
individual Grundy values.
\item[\textup{(iii)}] There is a bound \(b\) such that for every heap
size \(n\) and every integer \(0\le v<g(n)\), there is a short witness
for \(v\).
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose \(g\) has period \(p\) from \(N\ge1\). If a split has parts
\(a,c\ge N\), replace them by
\[
 a'=N+((a-N)\bmod p),\qquad c'=c+a-a'.
\]
This preserves their sum and both values. If either part is below \(N\)
no change is needed. This proves (ii) with \(b=N+p-1\). The definition
of mex gives (iii).

Assume (iii). Keeping only short moves preserves every option value
below the mex and cannot introduce the missing value. If \(K\) is the
largest removal, or zero when there is none, for \(n>K+b\) we obtain
\[
 g(n)=\mex\bigl(\{g(n-k):k\in U\}\cup
       \{g(i)\oplus g(n-k-i):k\in S,\ 1\le i\le b\}\bigr).
\]
There are at most \(|U|+b|S|\) option values, so the same number bounds
the mex. With \(g(i)\) for \(i\le b\) fixed, a block of
\(\max(1,K+b)\) consecutive values determines the next value. There are only
finitely many such blocks in the bounded tail. A block repeats, proving (i).
\end{proof}

\begin{corollary}\label{cor:fixed}
For each fixed \(b\) it is decidable whether \textup{(iii)} holds with
that bound.
\end{corollary}
\begin{proof}
Restrict play to short moves and let \(g_b\) be the resulting sequence.
The preceding recurrence gives a computable period \(p\) from some
\(N>b\). By induction, (iii) implies \(g_b=g\), since the short moves
give the correct mex. Conversely, equality supplies the witnesses.

Equality holds precisely when no omitted split has
\(g_b(k+a+c)=g_b(a)\oplus g_b(c)\). Such a split would contradict
equality, and in its absence adding the other moves back cannot change
any mex. It suffices to check \(k\in S\) and \(b<a,c<N+p\).
Replace each part at least \(N\) by its representative modulo \(p\)
in \([N,N+p)\). If a part changes, both parent sizes are at least
\(N\) and congruent modulo \(p\). Thus any violation gives a violation
in the finite range.
\end{proof}

\partproof{Relation to sparse spaces}
Theorem~\ref{th:split} combines two classical arguments~\cite{gs,ww,siegel}.
We make no priority claim. If \(D_0\) contains all tail values, (iii)
on that tail for \(v\in D_0\) suffices. Indeed \(g(n)\) is then the least
element of \(D_0\) missing from the short options, which still gives
only finitely many possible outputs.
For example, suppose an index-two subgroup of \((\N,\oplus)\) contains
\(g(n)\) for only finitely many \(n\). Take \(D_0\) to be the other
coset. A split with value in \(D_0\) has one part with value in the
subgroup, hence of bounded size. This gives the sparse space criterion
\cite[Part~IV, Theorem~2.9]{siegel}.

\partproof{A necessary split in the example}
For \(m\in\N\), put \(j_m=1296\cdot6\cdot4^m-1525\) and \(n_m=M(j_m)\).
Label 7 in~\eqref{eq:data} gives \(g(n_m)=810\). To obtain option
value \(12=\rho(n_m)\) we need a hit. Since \(j_m\in Z\setminus E\),
the only possible row in~\eqref{eq:gate} has parts \(C,D\), and there
is also a left sum representation. Thus \eqref{eq:separation} forces
the right input labels \(6,6\) and the shift \(r_7\).
The equation \(3\cdot4^a+3\cdot4^c=6\cdot4^m\) forces \(a=c=m\)
by binary expansion. Both indices are \(1296\cdot3\cdot4^m-1837\).
The unordered split is unique, with fixed removal and fixed difference
of parts. Thus its smaller part has size \(n_m/2-O(1)\).

\clearpage
\section{The numerical certificate}\label{app:code}
Run the following code with Python 3.9 or later
and assertions enabled. Part A checks Lemma~\ref{lem:arith} for
\eqref{eq:data}. Parts B--D verify (i)--(iii) in the proof of
Lemma~\ref{lem:game} and the size assertions in Section~\ref{sec:proof}.
\smallskip

\begin{Verbatim}[fontsize=\footnotesize,baselinestretch=0.82]
"""Finite certificate for the octal game of Sections 5 and 6."""
from functools import cache
from itertools import combinations_with_replacement as pairs

if not __debug__:
    raise SystemExit("Run without -O: assertions are the certificate.")

# A. Arithmetic encoding
d, labels = 1296, range(8)
t = (1, 2, 1, 1, 2, 2, 3, 6)
z = (-960, -954, -589, -709, -1309, -1285, -1837, -1525)
L = ((1,1), (0,0), (1,1), (1,1), (0,0), (0,0), (0,1), (0,1))
R = ((2,6), (4,7), (3,6), (2,6), (5,7), (4,7), (7,7), (6,6))
rules = {1: ((2,2), (1,3)), 2: ((1,1), (2,6)),
         3: ((1,2), (6,6)), 6: ((1,2), (3,3))}

def weight(p):
    return tuple(sorted(t[j] for j in p))

def offset(p):
    return sum(z[j] for j in p)

for i in labels:
    assert (weight(L[i]), weight(R[i])) == rules[t[i]]
    assert d*t[i] + z[i] >= 0
assert len({u % d for u in z}) == len(labels)
E = {d*t[i] + z[i] for i in labels if t[i] != 6}

def shifts(row):
    return [z[i] - offset(row[i]) for i in labels]

I, J = shifts(L), shifts(R)
assert min(I + J) > 0

def signatures(shifts):
    return {(i,p): (k + offset(p)) % d
            for i,k in enumerate(shifts) for p in pairs(labels, 2)}

left, right = signatures(I), signatures(J)
matches = {(u,v) for u in left for v in right if left[u] == right[v]}
assert matches == {((i,L[i]), (i,R[i])) for i in labels}

# B. Types, masks and split removals
Q = 512
P, B = 5*Q, 30*Q
A = [(2*Q+1, 0), (3*Q, 0), (3*Q+1, 1),
     (4*Q, 1), (4*Q+1, 2), (5*Q, 6)]
A += [((9+4*i)*Q, h) for i,h in enumerate((12,18,27,46,77))]
F, N, X = (60*Q+46, 192), (61*Q+12, 192), (61*Q+12, 298)
C, D = (120*Q+359, 260), (180*Q+298, 264)
V = [F, N, X, C, D]
T = A + V
take = set(range(1, Q+1)) | {a for a,h in A if a > 5*Q}
U = {k for k in range(1, 4*Q) if k % Q and k != Q-1}

def hits(k):
    return {(v,w) for v,w in pairs(sorted(T), 2)
            if (v[0] + w[0] + k) % Q == (v[1] ^ w[1])}

def clash(v, w, k):
    r = (v[0] - w[0] - k) % Q
    b = v[1] ^ w[1]
    return r == b or max(r,b) < 2
\end{Verbatim}
\clearpage
\begin{Verbatim}[fontsize=\footnotesize,baselinestretch=0.88]
def safe(k):
    return all(not clash(v,w,k) for v in V for w in T)

residues = range(3, Q-1, 2)
aux = set()
for s in residues:
    if hits(s) or not safe(s):
        continue
    for k in range(Q+s, B+1, Q):
        if all(n[0]-a[0] <= k or not clash(n,a,k)
               for n in A for a in A):
            aux.add(k)
            break
    else:
        raise AssertionError(s)

A0, H12, H46, H77 = A[0], A[6], A[9], A[10]
rows = [(H46, A0, F, E), (H12, A0, X, E),
        (X, C, F, I), (C, D, X, J),
        (X, H77, C, [0]), (C, H46, D, [0])]
gates = set()
for v,w,out,indices in rows:
    base = out[0] - v[0] - w[0]
    assert base % Q in residues and safe(base)
    assert hits(base) == {tuple(sorted((v,w)))}
    for s in indices:
        k = base + P*s
        assert k > B
        gates.add(k)

# C. Exact initial mexes using only the auxiliary removals
f = [n % Q for n in range(B+1)]
f[Q], f[Q+1] = 1, 0
for a,h in A:
    f[a] = Q+h

@cache
def splits(m):
    return {f[i] ^ f[m-i] for i in range(1, m//2+1)}

for n in range(1, B+1):
    options = {0} if n in take else set()
    options.update(f[n-k] for k in U if k < n)
    for k in aux:
        if n-k >= 2:
            options.update(splits(n-k))
    assert f[n] not in options and options.issuperset(range(f[n])), n

# D. Guaranteed tags for each progression and the size report
high = {a % Q for a,h in T}
for v in (F, X, C, D):
    n, tmax = v
    tags = {h ^ r for a,h in A for k in aux
            for r in [(n-a-k) % Q] if r not in high}
    missing = set(range(tmax+1)) - tags
    assert missing == ({192,298} if v == X else {tmax})

assert len(aux) == 185 and len(gates) == 32
assert max(take | U | aux | gates) == 5378427
print("Verified 185 auxiliary and 32 gate removals. Last index 5378427.")
\end{Verbatim}
\end{document}